\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Transferring integer witnesses through a quadratic extension},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Transferring integer witnesses through a quadratic extension}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Suppose an elliptic curve retains positive rank in an
extension of number fields. A representation in the base
ring of integers with finitely many rational primes inverted
and ordinary integer witnesses on true inputs transfers
with four extra variables under a leading coefficient condition.
Three elliptic points give a base for a local expansion and
encode the original witnesses. A height bound forces the
digits into the smaller field. For orders in quartic fields
containing a quadratic field this gives sixteen witnesses
using the published integer input, and eleven using the
five-integer preprint.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
established the original representation theorem over the
integers. Poonen~\cite{Poonen80} used an elliptic curve
retaining rank one to define a smaller ring of integers in
a larger one. Koymans and Pagano~\cite{KP22} proved
undecidability over rings of integers of number fields.
Zywina~\cite{Zywina78} constructed curves retaining rank
one in any quadratic extension of number fields.
Our question concerns the number of witnesses and uniformity
over subrings of a fixed field.

The two bounds for orders start with different integer
results. Sun~\cite{Sun21} uses ten integer witnesses with
one nonzero condition. Sun and Xie~\cite{SX} give a
preprint with five unrestricted integer witnesses.
Figure~\ref{fig:steps80} distinguishes the two arguments.

\begin{restated}{th:fields80}
Let \(K\subset F\) be number fields and \(S\) a finite set
of rational primes. Suppose that an elliptic curve over \(K\)
has the same positive rank over \(K\) and \(F\).
Write \(A_L=\mathcal O_L[S^{-1}]\).
Suppose a set \(D\subseteq\mathbb N\) has an integer polynomial
representation with \(n\) witnesses over \(A_K\), with
ordinary integer witnesses at every positive instance. The representation is given by a single polynomial.
Assume the last witness has positive degree and its leading
coefficient is a polynomial in the input alone, nonzero at
every input. Then one integer polynomial with \(n+4\)
witnesses represents \(D\) over every unital subring
\[
                 R\subseteq A_F,\qquad \operatorname{Frac}R=F .
\]
Every affirmative input has witnesses in \(R\cap\mathcal O_F\).
The construction is effective given the curve. For a quadratic
step \(F/K\) the curve can be chosen effectively.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[row sep=1.4em,column sep=3.2em]
 {\Z:\ 10,\ x_{10}\ne0}\arrow[r,"{+2}"]&
 {\mathcal O_K:\ 12}\arrow[r,"{+4}"]&{R:\ 16}\\
 {\Z:\ 5}\arrow[r,"{+2}"']&
 {\mathcal O_K:\ 7}\arrow[r,"{+4}"']&{R:\ 11}
\end{tikzcd}
\caption{Witness counts with \(S=\varnothing\) and two
successive quadratic steps. The first step uses the
compression argument in the accompanying manuscript.
The lower row uses the preprint.}
\label{fig:steps80}
\end{figure}

For example one may take \(F=\Q(\sqrt[4]{2})\),
\(K=\Q(\sqrt2)\) and \(R=\Z+11\mathcal O_F\).
The constructed witnesses on positive instances belong
to that order, while the polynomial is independent of
the conductor. We do not infer the same bounds for arbitrary
quartic number fields. The starting representations, height
multipliers and source assumptions are identified in the
accompanying manuscript~\cite{Full56}.
\section[Transfer through a quadratic step]{Transferring integer certificates through a quadratic extension}
\label{sec:fields80}

In Section~431 of~\cite{Full56} a single elliptic curve over
\(\Q\) had to keep its rank over the entire extension.
We can instead use a curve over an intermediate field.
There is a cost. Multiplication by rational integers on
its formal group no longer supplies arbitrary digits in the
local rings of the base field. A third elliptic point lets
us choose a base for the digits which is arbitrarily close
to a prescribed rational integer at the relevant places.

\begin{theorem}\label{th:fields80}
Let \(K\subset F\) be number fields and \(S\) a finite set
of rational primes. Suppose that an elliptic curve over \(K\)
has the same positive rank over \(K\) and \(F\).
Write \(A_L=\mathcal O_L[S^{-1}]\).
Suppose a set \(D\subseteq\mathbb N\) has an integer polynomial
representation with \(n\) witnesses over \(A_K\), with
ordinary integer witnesses at every positive instance. The representation is given by a single polynomial.
Assume the last witness has positive degree and its leading
coefficient is a polynomial in the input alone, nonzero at
every input. Then one integer polynomial with \(n+4\)
witnesses represents \(D\) over every unital subring
\[
                 R\subseteq A_F,\qquad \operatorname{Frac}R=F .
\]
Every affirmative input has witnesses in \(R\cap\mathcal O_F\).
The construction is effective given the curve. For a quadratic
step \(F/K\) the curve can be chosen effectively.
\end{theorem}

\begin{corollary}\label{cor:fields80}
Let \(F\) be any quartic number field with a quadratic subfield.
Using the source representation of Theorem~315.3 of~\cite{Full56},
for each finite \(S\) every computably enumerable subset of
\(\mathbb N\) is represented by one integer polynomial with
twelve witnesses over all the rings \(R\) above. This includes
every order in \(F\), with no Galois or splitting hypothesis.
If a quadratic subfield is imaginary, ten witnesses suffice
using the compiler assumptions of Theorem~414.1 of~\cite{Full56}.
For \(S=\varnothing\) eleven suffice using the five-variable input of~\cite{SX} and
Corollary~20.3 of~\cite{Full56}.
\end{corollary}
\begin{proof}
Take a quadratic subfield \(K\) and use respectively
Theorem~431.1 of~\cite{Full56} (using Theorem~315.3 of~\cite{Full56}), Theorem~414.1 of~\cite{Full56}
or Corollary~20.3 of~\cite{Full56} over \(K\).
For the last construction, conditional on the five-variable input of~\cite{SX}, the integral witnesses on true
inputs are the ordinary integer lifts in the compression
argument. To arrange the leading coefficient apply the
representation to the computably enumerable set of
\((e+j)^2+e\) with \(e\in D,\ j\ge0\). As in the proof
of Theorem~388.2 of~\cite{Full56}, use a primitive direction off
the top form and then fix \(j\) beyond the finitely many
exceptional codes. An identically zero source can be replaced by \(x_1\). If a positive witness degree is needed,
multiply first by \(1+x_1^{2h}\) with \(h\) a power of
two large enough that a primitive \(4h\)-th root of unity
cannot lie in \(K\). Apply Theorem~\ref{th:fields80}.
\end{proof}

The assertion adds a step to a representation with rational
integer witnesses. The new witnesses need not be rational.
The theorem alone therefore does not iterate indefinitely.
For some fields the preceding sections give smaller bounds.

\subsection{A base in the intermediate field}

\begin{proof}[Proof of Theorem~\ref{th:fields80}]
Use a short integral model
\[
 E:\quad y^2=x^3+\alpha x+\beta,\qquad
 \alpha,\beta\in\mathcal O_K,\qquad f(T)=T+\alpha T^3+\beta T^4.
\]
Take distinct rational primes \(q_1,q_2>3\) outside \(S\)
of good reduction for this model at every place above them.
If \(t\in F^\times\) has positive order above both primes
and \(f(t)\) is a square in \(F\), then \(t\in K\).
Indeed the point of abscissa \(1/t\) differs from each
conjugate over \(K\) by a torsion point, since a multiple
belongs to \(E(K)\). Both reduce to the identity at all
places above both primes in a normal closure. Their
difference vanishes by the two-prime argument of
Section~431 of~\cite{Full56}.

Write the source coordinates as \(\mathbf u,t_0\), with
\(\mathbf u\) of length \(n-1\), and let \(d=d(e)\)
be the leading coefficient. Set \(w=dt_0\), using the
monic equation for \(w\) as in Section~388 of~\cite{Full56}.
Use digits \(\mathbf z=(\mathbf u,w)\) and choose
\[
                  M=24q_1q_2d\, M_0(e,\mathbf u),
\]
where the bounded-degree multiplier of
Section~431 of~\cite{Full56} gives
\[
                  \mu_S(M)>\log2+2\max_i h_0(z_i)
\]
whenever \(w\in F\) satisfies its equation and
\(\mathbf u\in A_F^{n-1}\). This is possible by the
monic root bound, since \(d\) contributes nonnegative
mass. For \(S=\varnothing\) use the multiplier for \(S_*=\{2\}\)
as in Section~431 of~\cite{Full56}, both here and in the
height separation below. For ordinary inputs and ordinary \(\mathbf u\)
the multiplier \(M\) is a nonzero rational integer.

Use four new coordinates \(A,B,C,X\) and set
\begin{equation}\label{eq:threepoints80}
\begin{aligned}
 a&=1+MA,& b&=MB,& j&=1+b,& t&=b/a,\\
 H&=M(1+MC)/j,&
 L(Z)&=1+2\sum_{i=1}^n z_i Z^i,\\
 t_2&=t(1+H),&
 t_3&=t\left(L(H)^2+4H^{n+1}X/j\right).
\end{aligned}
\end{equation}
Here \(a,j,1+MC\) cannot vanish by reduction above \(q_1\).
Assume for now \(B\ne0\), \(w\in F\) and all three values
\(f(t),f(t_2),f(t_3)\) are squares in \(F\).
At all places over \(q_1,q_2\), \(t\) has positive order,
\(H\) has positive order and both ratios \(t_i/t\)
reduce to one. Thus \(t,t_2,t_3\) and \(H\) are in \(K\).

At a place outside \(S\) dividing \(M\), both \(t,H\)
have positive order at least the order of \(M\).
At any such place, and at all places conjugate to it
over \(K\), \(j\) is a unit. In fact \(t\) has positive
order there and \(b=ta\) with \(a\) integral.
Consequently, in a normal closure, the congruence
\[
                   t_3/t\equiv L(H)^2\pmod{4H^{n+1}}
\]
also holds with every digit replaced by its image under
any embedding \(\sigma\) over \(K\), at each place above
the divisors of \(M\) outside \(S\). Subtract the squares.
Their two bases sum to twice a unit, giving
\[
       \sum_{i=1}^n(z_i-\sigma z_i)H^{i-1}
                          \equiv0\pmod{H^n}.
\]
A nonzero first difference would have height at least
\(\mu_S(M)\). The height inequality for a difference
excludes this. Dividing by \(H\) and repeating proves
\(\mathbf z\in A_K^n\). We did not need \(M\) itself
to be fixed by \(\sigma\).

\subsection{Realising the three points}

Take ordinary integer digits from an affirmative source
solution. We give the construction for every integer
\(c\ge1\), arranging all visible coordinates in
\(\Z+c\mathcal O_F\). Every ring in the theorem contains
such a ring. Indeed multiplying elements of \(R\) by
rational integer denominators gives elements of
\(R\cap\mathcal O_F\) whose rational span is a finite
dimensional domain and hence a field. It must be \(F\),
so the intersection contains a full lattice.

Put \(m=|cM|\). For \(P\in E(K)\) write \(T(P)=1/x(P)\).
Choose a nontorsion point sufficiently close to the identity
at every place dividing \(m\), and put \(t=T(P)\).
We can make \(t\) divisible locally by \(m^{n+6}\) by
taking a common multiple within the open formal subgroups.
At every positive place of \(t\), meaning a finite place
where \(t\) has positive order, and every positive integer
\(k\), one has locally
\begin{equation}\label{eq:local80}
                 T([k]P)/t\equiv k^2\pmod t .
\end{equation}
Indeed the integral parameter \(z=-x/y\) satisfies
\(z^2=t/(1+\alpha t^2+\beta t^3)\). Multiplication by \(k\)
is an odd integral series starting with \(kz\), giving
the congruence even at two and at bad reduction.

Choose a positive integer \(k_2\) with
\(k_2^2\equiv1+M\bmod m^{n+6}\) locally at every rational
prime dividing \(M\). This is possible since \(1+M\)
is one modulo those odd primes and one modulo eight.
At all other rational primes below positive places of \(t\)
take \(k_2\equiv2\) modulo the prime. The latter primes exceed
three. These are compatible conditions by the Chinese remainder
theorem. Put \(h_0'=k_2^2-1\), and choose a positive \(k_3\)
congruent to \(L(h_0')\) modulo \(m^{n+6}\).
Take \(t_i=T([k_i]P)\) for \(i=2,3\). A point of infinite
order could have zero abscissa on a general short model,
but these multiples are inside the formal group at the
primes above \(q_1\), so the abscissas have poles there.
Define
\[
         H=t_2/t-1,\quad
         D_2=H/M,\qquad D_3=\frac{t_3/t-L(H)^2}{4H^{n+1}}.
\]
At every place dividing \(m\), \(H\equiv h_0'\bmod m^{n+6}\),
and the order of \(H\) equals that of \(M\). In particular
\(H\ne0\). At the remaining positive places of \(t\),
\(H\) reduces to three and is a unit. Thus \(D_2,D_3\)
are integral at every positive place of \(t\), and at
places dividing \(m\) we have
\[
 D_2\equiv h_0'/M\bmod m^2,\qquad D_3\equiv0\bmod m.
\]
The second assertion follows by dividing the precision
\(m^{n+6}\) by \(4H^{n+1}\). In particular
\((h_0'/M-1)/M\) is a rational integer.

To retain the original denominator test put
\[
 c_1=1+d^2,\qquad c_2=1+(dc_1)^2,\qquad
 G(Z)=(1+c_1Z)(1+c_2Z).
\]
When \(S\ne\varnothing\), replace \(d\) in the two
definitions of \(c_i\) by \(d\prod_{p\in S}p\).
The two numbers exceed one and are coprime to each other,
to \(d\) and to every prime of \(S\).

We now choose \(a\in\mathcal O_K\) and set \(b=ta\).
At the positive places of \(t\) impose
\[
 a\equiv1+MA_0\pmod{cMt},\qquad G(A_0+t_0)\equiv0\pmod{ct}
\]
for a common rational integer \(A_0\). Such an integer exists
by lifting a linear factor with unit slope at every underlying
prime, to the maximum precision required there.
At all other finite places require \(b\) integral and
\(1+b\) divisible locally by the denominators of both \(D_i\).
Where either \(D_i\) has a pole choose \(a\) close enough
to \(-1/t\), which is integral there. Where \(t\) has a pole
and both \(D_i\) are integral, it suffices to take \(a\)
divisible by that pole denominator. These are finitely many
conditions on \(a\), soluble by the Chinese remainder theorem.
Then
\[
 A=(a-1)/M,\quad B=b/M,\quad
 C=(jD_2-1)/M,\quad X=jD_3
\]
are integral. In particular \(j=1+b\equiv1\bmod m^{n+6}\)
at the places of \(m\). There \(A\equiv A_0\bmod c\),
\(B,X\equiv0\bmod c\) and \(C\equiv(h_0'/M-1)/M\bmod c\).
Moreover
\begin{equation}\label{eq:last80}
           aG(A+t_0)/B=M G(A+t_0)/t\in c\mathcal O_K
\end{equation}
by construction at the positive places of \(t\), including
all places dividing \(c\), and by integrality elsewhere.
The finite examples in \path{checks/check_fields80.py}
check formal ratios and the congruences for three digit lists.
The preceding construction proves simultaneous lifting, with
\eqref{eq:threepoints80} holding exactly.

\subsection{Eliminating the field constants}

Choose an integral primitive element \(\theta\) of \(F/\Q\).
Express \(\alpha,\beta\) as rational polynomials in it.
Use hidden roots \(w,\theta\) of their respective monic
equations, followed by three hidden roots of the equations
\[
        y_i^2=D_*^2 f(t_i),\qquad t_1=t,\qquad i=1,2,3,
\]
where \(D_*\) is a sufficiently large power of \(aj\)
times a fixed positive integer so that the three right
sides are integer polynomials. This is possible by
\eqref{eq:threepoints80}. Its value is never zero.
Write \((r_1,\ldots,r_5)=(w,\theta,y_1,y_2,y_3)\).
Use one last visible witness \(r\) and take the determinant
of multiplication by
\[
       d^2\left(B\left(r-\sum_{i=1}^5\mathcal L^i r_i\right)
                         -aG(A+w/d)\right)
\]
in the finite free algebra given by the monic equations.
This gives one integer polynomial with
\(\mathbf u,A,B,C,X,r\) as the \(n+4\) witnesses.
At every specialisation vanishing is equivalent to a complex
branch with the displayed expression zero, by the maximal
ideal argument of Section~427 of~\cite{Full56}.

On any such branch \(B\ne0\). Otherwise \(A+w/d\)
would be \(-1/c_i\), impossible above any prime of \(c_i\)
since \(w\) is integral outside \(S\) by monicity.
Take \(\mathcal L=B L_0\), where \(L_0\) is a height
multiplier as in~\cite[(1216)]{Full56} for
\((e,\mathbf u,A,B,C,X)\). The loss in the height lower
bound is at most \(h_0(B)\), so its constant can be chosen
large enough for the separation argument of
Section~427 of~\cite{Full56}. Indeed the five roots and the
quotient \(aG(A+w/d)/B\) have heights bounded by an
effective constant times one plus the sum of the visible
heights excluding \(r\). Subtracting any conjugate equality
over \(F\) changing a root gives a nonzero equation in
\(\mathcal L\), its highest coefficient the difference of
the highest changed roots. The polynomial root bound then
contradicts the chosen height. Thus all five roots are in
\(F\) and integral outside \(S\).

The recovered primitive element generates \(F\), so its
choice corresponds to an automorphism of \(F\), even if
\(F/\Q\) is not normal. Apply the inverse automorphism
to the full solution in \(A_F\) before using the three
points. This restores the intended \(\alpha,\beta,K\).
The quotient in~\eqref{eq:last80} with \(w/d\) replacing
\(t_0\) belongs to \(A_F\). At any prime outside \(S\)
dividing \(d\), \(a\) is a unit and a pole of \(w/d\)
would give two poles in \(G(A+w/d)\), impossible.
The descent proved above gives \(\mathbf u,w\in A_K\),
and hence \(w/d\in A_K\). The source gives \(e\in D\).

Conversely take the actual \(\theta\), the original integer
witnesses, and the lifts above. The three scaled square
roots belong to \(\mathcal O_K\) by integrality. Since
\(B\in c\mathcal O_K\), every translated term belongs to
\(c\mathcal O_F\). Together with~\eqref{eq:last80} this
gives \(r\in c\mathcal O_F\) and proves the assertion for
every ring in the theorem. Using a primitive element of
the entire field avoids a possible false implication from
a conjugate of \(K\) whose embedding need not extend to
an automorphism of \(F\).

Finally, for \([F:K]=2\) use~\cite[Theorems~1.2 and 1.5]{Zywina78}.
The search of Section~431 of~\cite{Full56} works over \(K\)
with two changes. For positive rank enumerate points and
test for nontorsion using reduction at two distinct good
residue characteristics. The product of the two reduction
group orders kills all torsion by the reduction-kernel
argument. For the twist's two descent lists, replace the
signed divisors of each \(b\) by representatives of the
square classes of even order outside the primes of \(b\).
These form an effective finite group. Indeed, in the
ring with those primes inverted, the ideal of such an
element is a square, whose square-root ideal class has
order dividing two. Enumerate this class group torsion,
take generators of squares of representative ideals and
multiply by the units modulo squares, using the usual
number field algorithms. The same homogeneous equations
as there are tested over all completions, clearing
denominators locally. The nonsoluble cases are detected
by finite precision or archimedean inequalities.
Zywina's two Selmer computations for the twist, in the
proof of Theorem~1.5, again ensure that the search terminates.
\end{proof}

\begin{corollary}\label{cor:published80}
For the orders of any fixed quartic number field containing
a quadratic subfield, sixteen witnesses suffice with the
published integer input of Sun~\cite[Theorem~1.1(ii)]{Sun21}.
The polynomial is common to all orders of that field.
\end{corollary}
\begin{proof}
For a quadratic subfield use the twelve witnesses of
Corollary~20.3 of~\cite{Full56} obtained from Sun's ten-variable
representation with its nonzero coordinate. The lifting
paragraph of Section~20 of~\cite{Full56} gives all twelve
witnesses in \(\Z\) at true inputs. Arrange the leading
coefficient as in Corollary~\ref{cor:fields80}, take
\(S=\varnothing\), and apply Theorem~\ref{th:fields80}.
Every order has the required fraction field.
\end{proof}

This last application does not require the few-variable
preprint~\cite{SX}. In particular the argument applies to
\(\Q(\sqrt[4]{2})\) with intermediate field \(\Q(\sqrt2)\).
The polynomial \(z^4-2\) is Eisenstein at two. This real
field omits the nonreal conjugates of \(\sqrt[4]{2}\)
and so is not normal over \(\Q\).

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}